\documentclass[pdflatex,sn-mathphys-num]{sn-jnl}

\usepackage{graphicx}
\usepackage{multirow}
\usepackage{amsmath,amssymb,amsfonts}
\usepackage{amsthm}
\numberwithin{equation}{section}
\usepackage{mathrsfs}
\usepackage[title]{appendix}
\usepackage{xcolor}
\usepackage{subcaption}
\usepackage{caption}
\usepackage{textcomp}
\usepackage{manyfoot}
\usepackage{booktabs}
\usepackage{mathtools}
\usepackage{algorithm}
\usepackage{algorithmicx}
\usepackage{algpseudocode}
\usepackage{listings}
\usepackage{tikz}
\usetikzlibrary{math,calc,decorations.pathreplacing,decorations.pathmorphing,decorations.shapes,arrows.meta,fit,backgrounds,shapes.geometric}
\usetikzlibrary{circuits.logic.US}
\usepackage{tikz-3dplot}

\hypersetup{
  colorlinks=true,
  linkcolor=black,
  urlcolor=black,
  citecolor=black,
  filecolor=black
}

\definecolor{pythonBackground}{RGB}{248,249,251}
\definecolor{pythonFrame}{RGB}{205,210,218}
\definecolor{pythonKeyword}{RGB}{33,85,138}
\definecolor{pythonComment}{RGB}{86,116,86}
\definecolor{pythonString}{RGB}{153,76,0}
\lstdefinestyle{pythonstyle}{
    language=Python,
    backgroundcolor=\color{pythonBackground},
    basicstyle=\ttfamily\scriptsize,
    keywordstyle=\color{pythonKeyword}\bfseries,
    commentstyle=\color{pythonComment}\itshape,
    stringstyle=\color{pythonString},
    numbers=left,
    numberstyle=\tiny\color{gray!70!black},
    numbersep=8pt,
    frame=single,
    rulecolor=\color{pythonFrame},
    framerule=0.4pt,
    framesep=5pt,
    breaklines=true,
    breakatwhitespace=false,
    showstringspaces=false,
    keepspaces=true,
    columns=fullflexible,
    tabsize=4,
    upquote=true,
    xleftmargin=2.4em,
    framexleftmargin=2em,
    captionpos=t,
    aboveskip=1em,
    belowskip=1em,
}

{\tableorg[#1]%
\tablebodyfont%
\renewcommand\footnotetext[2][]{{\removelastskip\vskip3pt%
\let\tablebodyfont\tablefootnotefont%
\hskip0pt\if!##1!\else{\smash{$^{##1}$}}\fi##2\par}}%
}{\endtableorg}

\usepackage{float}

\usepackage{lmodern}
\usepackage{newtxtext}
\usepackage{newtxmath}
\usepackage{listings}

\usepackage[noabbrev]{cleveref}

\crefname{ALG@line}{line}{lines}
\Crefname{ALG@line}{Line}{Lines}
\crefname{problem}{Problem}{Problems}
\Crefname{problem}{Problem}{Problems}
\crefname{appsubsection}{Appendix}{Appendices}
\Crefname{appsubsection}{Appendix}{Appendices}
\crefname{example}{Example}{Examples}
\Crefname{example}{Example}{Examples}
\crefname{paragraph}{Section}{Sections}
\Crefname{paragraph}{Section}{Sections}

\crefname{lstlisting}{Listing}{Listings}
\Crefname{lstlisting}{Listing}{Listings}

\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{patterns}

\usepackage{geometry} 
\usepackage[T1]{fontenc}
\usepackage{titlesec}

\usepackage{longtable}
\usepackage{array}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\begin{document}

\title[Improved basis-change transformations for $2 \times 2$ matrix multiplication]{Improved basis-change transformations for $2 \times 2$ matrix multiplication}

\author*[1]{\fnm{Hugo Møller} \sur{Nielsen}}\email{hugomn2002@gmail.com}

\affil[1]{\orgdiv{Mathematical Institute for Machine Learning and Data Science (MIDS)},
	\orgname{Catholic University of Eichstätt-Ingolstadt (KU)},
	\orgaddress{\city{Ingolstadt}, \postcode{85049}, \country{Germany}}}

\abstract{
	To the best of our knowledge, we present a state-of-the-art change-of-basis algorithm 
    for $2 \times 2$ matrix multiplication under the Karstadt--Schwartz-style basis change 
    regime \cite{SchwartzVaknin2023}.
	We do this by introducing basis-change matrices $B_U$, $B_V$, and $B_W$ that each require
	only a single addition and hence give rise to a matrix-multiplication algorithm performing
	\begin{align*}
		5n^{\log_2{7}} - 4n^2 + \frac{3}{4}n^2 \log_2{n},
	\end{align*}
	arithmetic operations when multiplying two $n \times n$ matrices, with $n$ a power of $2$.
	This improves on the previous best bound, which had last term $\frac{3}{2}n^2\log_2{n}$.
}

\keywords{matrix multiplication, addition minimization, additive complexity, Strassen's algorithm}

\maketitle

\section{Introduction}
The Karstadt--Schwartz-style basis change is a well-studied method, and we will not repeat the
method here. For background on the Karstadt--Schwartz-style basis-change method, see
\cite{SchwartzVaknin2023,KarstadtSchwartz2020,KarstadtSchwartz2017,nielsen2026matrixmultiplication}.
Let $R$ be an arbitrary ring, and let $A,B \in R^{2 \times 2}$ be matrices over this ring.
We use column-major vectorization, $\vec{A} = \begin{bmatrix} a_{11} & a_{21} & a_{12} & a_{22} \end{bmatrix}^\intercal$.
Here and below, when counting additions, we will use the convention that a subtraction also
counts as an addition, see \cite{VanZeeSmith2016,Blaeser2013,nielsen2026matrixmultiplication}.
Let the matrices $U,V,W \in \mathbb{Z}^{7 \times 4}$ satisfy
\begin{align}
	\vec{AB} = W^\intercal \left((U\vec{A}) \odot (V\vec{B})\right), \label{eq:fundamental_matmul}
\end{align}
for all matrices $A,B \in R^{2 \times 2}$.
Moreover, let $B_U,B_V,B_W \in \mathbb{Z}^{4 \times 4}$ be invertible over $\mathbb{Z}$.
For arbitrary $x \in R^4$, let $\beta_U, \beta_V, \beta_W$ denote
the number of additions required to compute respectively $B_U x$, $B_V x$, and
$B_W^\intercal x$.
Finally, denote  by $\alpha_U$, $\alpha_V$, and $\alpha_W$ the number of additions
required to compute respectively $\tilde U x$, $\tilde V x$, and $\tilde W^\intercal y$
for arbitrary $x \in R^{4}$, and $y \in R^{7}$, with
\begin{align*}
	\tilde U & = U B_U^{-1}, &
	\tilde V & = V B_V^{-1}, &
	\tilde W & = W B_W^{-1}.
\end{align*}

\begin{theorem} \label{thm:helper_thm}
	For $n \in \mathbb{N}$ an integer-power of $2$ we can multiply matrices $A,B \in R^{n \times n}$ in
	\begin{align} \label{eq:thm_1}
		\left(1 + \frac{\alpha_U + \alpha_V + \alpha_W}{3}\right)n^{\log_2{7}} - \frac{\alpha_U + \alpha_V + \alpha_W}{3} n^2 + \frac{\beta_U + \beta_V + \beta_W}{4}n^2 \log_2{n}
	\end{align}
	arithmetic operations.
\end{theorem}
\begin{proof}
	See Claim~2.9, Claim~2.12, and Corollary~2.15 in \cite{SchwartzVaknin2023}.
\end{proof}

Now consider matrices
\begin{align*}
	U & =\begin{bmatrix}
		     1  & 0  & 0 & 0 \\
		     0  & 0  & 1 & 0 \\
		     0  & 1  & 0 & 0 \\
		     0  & -1 & 1 & 1 \\
		     0  & 0  & 1 & 1 \\
		     0  & -1 & 0 & 1 \\
		     -1 & -1 & 1 & 1
	     \end{bmatrix},  &
	V & =\begin{bmatrix}
		     1  & 0  & 0 & 0 \\
		     0  & 1  & 0 & 0 \\
		     -1 & -1 & 1 & 1 \\
		     0  & -1 & 1 & 1 \\
		     0  & 0  & 1 & 1 \\
		     0  & -1 & 0 & 1 \\
		     0  & 0  & 1 & 0
	     \end{bmatrix},  &
	W & =\begin{bmatrix}
		     1 & 0  & 0  & 0  \\
		     1 & -1 & 1  & -1 \\
		     0 & -1 & 0  & 0  \\
		     0 & -1 & 1  & -1 \\
		     0 & 1  & 0  & 1  \\
		     0 & 0  & -1 & 1  \\
		     0 & 0  & -1 & 0
	     \end{bmatrix},
\end{align*}
with basis-change matrices
\begin{align} \label{eq:basis_changes}
	S = B_U = B_V & =\begin{bmatrix}
		                 1 & 0 & 0 & 0 \\
		                 0 & 1 & 0 & 0 \\
		                 0 & 0 & 1 & 0 \\
		                 0 & 0 & 1 & 1
	                 \end{bmatrix},  &
	S^{-1} = B_W  & =\begin{bmatrix}
		                 1 & 0 & 0  & 0 \\
		                 0 & 1 & 0  & 0 \\
		                 0 & 0 & 1  & 0 \\
		                 0 & 0 & -1 & 1
	                 \end{bmatrix}.
\end{align}
It is straightforward to verify that the matrix triple
$U,V,W$ satisfies \cref{eq:fundamental_matmul}, and that
$B_U, B_V$, and $B_W$ are invertible over $\mathbb{Z}$.
Moreover, clearly $\beta_U = \beta_V = \beta_W = 1$,
giving us the trailing term $\frac{3}{4}n^2 \log_2{n}$ in
\cref{eq:thm_1}.

We can compute $\tilde U, \tilde V$, and $\tilde W$ as follows
\begin{align*}
	\tilde U & = U B_U^{-1} = \begin{bmatrix}
		                          1  & 0  & 0  & 0 \\
		                          0  & 0  & 1  & 0 \\
		                          0  & 1  & 0  & 0 \\
		                          0  & -1 & 0  & 1 \\
		                          0  & 0  & 0  & 1 \\
		                          0  & -1 & -1 & 1 \\
		                          -1 & -1 & 0  & 1
	                          \end{bmatrix}, &
	\tilde V & = V B_V^{-1} = \begin{bmatrix}
		                          1  & 0  & 0  & 0 \\
		                          0  & 1  & 0  & 0 \\
		                          -1 & -1 & 0  & 1 \\
		                          0  & -1 & 0  & 1 \\
		                          0  & 0  & 0  & 1 \\
		                          0  & -1 & -1 & 1 \\
		                          0  & 0  & 1  & 0 \\
	                          \end{bmatrix}, &
	\tilde W & = W B_W^{-1} = \begin{bmatrix}
		                          1 & 0  & 0  & 0  \\
		                          1 & -1 & 0  & -1 \\
		                          0 & -1 & 0  & 0  \\
		                          0 & -1 & 0  & -1 \\
		                          0 & 1  & 1  & 1  \\
		                          0 & 0  & 0  & 1  \\
		                          0 & 0  & -1 & 0  \\
	                          \end{bmatrix}
\end{align*}
The linear transformations induced by $\tilde U$ and $\tilde V$ can be computed
using $3$ additions each as follows:
\begin{align*}
	s_1 & = x_4 - x_2, &
	s_2 & = s_1 - x_3, &
	s_3 & = s_1 - x_1.
\end{align*}
such that
\begin{align*}
	\tilde U x & = \begin{bmatrix}
		               x_1 & x_3 & x_2 & s_1 & x_4 & s_2 & s_3
	               \end{bmatrix}^\intercal \\
	\tilde V x & = \begin{bmatrix}
		               x_1 & x_2 & s_3 & s_1 & x_4 & s_2 & x_3
	               \end{bmatrix}^\intercal \\
\end{align*}
for all $x \in R^{4}$. Therefore $\alpha_{U} = \alpha_{V} = 3$.
The linear transformation induced by $\tilde W^\intercal$
can be computed using $6$ additions as follows:
\begin{align*}
	t_1 & = M_5-M_4, & t_2 & = t_1-M_2, \\
	y_1 & = M_1+M_2, & y_2 & = t_2-M_3, \\
	y_3 & = M_5-M_7, & y_4 & = t_2+M_6,
\end{align*}
such that
\begin{align*}
	\tilde W^\intercal M = \begin{bmatrix}
		                       y_1 & y_2 & y_3 & y_4
	                       \end{bmatrix}^\intercal
\end{align*}
for any $M \in R^7$. From which it follows that
$\alpha_{W} = 6$.

By \Cref{thm:helper_thm} we can thus multiply two $n \times n$ matrices
using a Karstadt--Schwartz-style basis-change in
\begin{align*}
	5n^{\log_2{7}} - 4n^2 + \frac{3}{4}n^2\log_2{n}
\end{align*}
arithmetic operations, using the basis-change induced by
the matrices $B_U$, $B_V$, and $B_W$ defined in \cref{eq:basis_changes}.

\appendix
\section{Verification}
The following Python program provides a simple verification of the scheme.

\begin{lstlisting}[
	style=pythonstyle,
	caption={Small verification script (\texttt{verify.py}).},
	label={lst:small-verify}
]
"""
Artisinally hand-crafted code
"""
import numpy as np
import sympy as sp

inv = np.linalg.inv
S = np.array([[1, 0, 0, 0], [0, 1, 0, 0], [0, 0, 1, 0], [0, 0, 1, 1]]).astype(int)
assert(not any(((S @ inv(S).astype(int)) - np.eye(4)).flatten())) # inv over Z sanity check

U = np.array( [ [1, 0, 0, 0], [0, 0, 1, 0], [0, 1, 0, 0], [0, -1, 1, 1], [0, 0, 1, 1], [0, -1, 0, 1], [-1, -1, 1, 1] ]).astype(int)
V = np.array( [ [1, 0, 0, 0], [0, 1, 0, 0], [-1, -1, 1, 1], [0, -1, 1, 1], [0, 0, 1, 1], [0, -1, 0, 1], [0, 0, 1, 0] ]).astype(int)
W = np.array( [ [1, 0, 0, 0], [1, -1, 1, -1], [0, -1, 0, 0], [0, -1, 1, -1], [0, 1, 0, 1], [0, 0, -1, 1], [0, 0, -1, 0] ]).astype(int)

A_vec = sp.Matrix([sp.Symbol(f"A_{j}{i}", commutative=False) for i in range(1,3) for j in range(1,3)])
B_vec = sp.Matrix([sp.Symbol(f"B_{j}{i}", commutative=False) for i in range(1,3) for j in range(1,3)])

# sanity check that U,V,W encodes matrix multiplication
print("#" * 32)
hadamard = sp.matrices.dense.matrix_multiply_elementwise
print(f"{sp.simplify(W.T @ hadamard((U @ A_vec), (V @ B_vec)))=}")

U_tilde = U @ inv(S).astype(int)
V_tilde = V @ inv(S).astype(int)
W_tilde = W @ S
print("#" * 32)
print(f"{U_tilde=}")
print(f"{V_tilde=}")
print(f"{W_tilde.T=}")

def compute_U(x):
    s_1 = x[3] - x[1] # 1 add
    s_2 = s_1 - x[2]  # 2 add
    s_3 = s_1 - x[0]  # 3 add
    return sp.Matrix([x[0], x[2], x[1], s_1, x[3], s_2, s_3])
def compute_V(x):
    s_1 = x[3] - x[1] # 1 add
    s_2 = s_1 - x[2]  # 2 add
    s_3 = s_1 - x[0]  # 3 add
    return sp.Matrix([x[0], x[1], s_3, s_1, x[3], s_2, x[2]])
def compute_W(M):
    t_1 = M[4] - M[3] # 1 add
    t_2 = t_1 - M[1]  # 2 add
    y_1 = M[0] + M[1] # 3 add
    y_2 = t_2 - M[2]  # 4 add
    y_3 = M[4] - M[6] # 5 add
    y_4 = t_2 + M[5]  # 6 add
    return sp.Matrix([y_1, y_2, y_3, y_4])

print("#" * 32) 
x = sp.Matrix([sp.Symbol(f"x_{i}") for i in range(1,5)])
y = sp.Matrix([sp.Symbol(f"x_{i}") for i in range(1,8)])
print(f"Should be a bunch of zeros only:")
print(f"{U_tilde @ x - compute_U(x)=}")
print(f"{V_tilde @ x - compute_V(x)=}")
print(f"{W_tilde.T @ y - compute_W(y)=}")
\end{lstlisting}

\bmhead{Declaration of use of generative AI}
GPT-6-Astra was used for finding this result. The manuscript
is prepared by me, with minor language editing and grammar
help from \textbf{the machine}.
I take full responsibility for the final manuscript.


\end{document}